\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,mathpazo,enumitem,fancyhdr,tikz,microtype}
\usepackage[left=28mm,right=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usetikzlibrary{arrows.meta,calc}
\definecolor{navy}{HTML}{17304A}
\definecolor{teal}{HTML}{006B68}
\definecolor{rust}{HTML}{AD431C}
\definecolor{faint}{HTML}{DCE7EC}

\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdftitle={Recognizing and counting induced grid drawings of subcubic trees of pathwidth two},pdfauthor={Mingon Kim}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\nand}{\operatorname{NAND}}

\newcommand{\sat}{\#\operatorname{sat}}
\newcommand{\sharpP}{\mathsf{\#P}}
\newcommand{\np}{\mathsf{NP}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\grid}{\mathcal G}
\newcommand{\card}[1]{\lvert #1\rvert}

\setlist{itemsep=2pt,topsep=4pt}
\title{Recognizing and counting induced grid drawings of subcubic trees of pathwidth two}
\author{Mingon Kim}
\begin{document}
\thispagestyle{plain}
\noindent{\color{teal}\small\sffamily\bfseries GRAPH DRAWING \enspace / \enspace COMPUTATIONAL COMPLEXITY\hfill RESEARCH ARTICLE}\par
\vspace{3mm}
\noindent{\color{navy}\LARGE\bfseries Recognizing and counting induced grid\\[2pt] drawings of subcubic trees of pathwidth two\par}
\vspace{3mm}
\noindent{\large Mingon Kim}\hfill{\small 28 December 2026}\par
\noindent{\small Independent researcher \enspace$\cdot$\enspace \href{https://mingon.web.app/ko/}{mingon.web.app}}\par
\vspace{1mm}\noindent{\color{teal}\rule{0.17\linewidth}{1pt}}
\begin{abstract}
An induced grid drawing assigns distinct integer points to the vertices of a graph
so that adjacency is equivalent to unit Manhattan distance.
We prove that recognition is NP-complete for trees of maximum degree three,
pathwidth two and bandwidth at most 27, even when every degree-two vertex
has two degree-three neighbours. Recognition on trees of pathwidth at most one
takes linear time. Our reduction turns a Boolean circuit into a tree such that
every accepting input has the same explicitly computable number of labelled
drawings up to translation. Exact counting is \(\sharpP\)-complete under polynomial-time
metric reductions, and the hardness persists for trees promised to have a drawing.
The same construction fixes the least host order for a family of two-level
convex embeddings. We give a \(2^{O(\sqrt N\log(N+1))}\)-time counting algorithm
for connected \(N\)-vertex graphs and exclude \(2^{o(\sqrt N)}\)-time recognition
on the restricted trees under sparse ETH.
\end{abstract}

\section{A threshold for trees}
Let \(\grid\) be the square lattice on \(\ZZ^2\). A drawing of a finite simple graph
\(G\) is an injection \(f:V(G)\to\ZZ^2\). We call it \emph{induced} if
\[
      uv\in E(G)\quad\Longleftrightarrow\quad
      \|f(u)-f(v)\|_1=1 \qquad (u\ne v).
\]
For a connected labelled graph write \(D(G)\) for the number of induced drawings
modulo translation. We fix a designated vertex at the origin. We retain rotations
and reflections. An unwanted contact is a pair of nonadjacent vertices placed
at distance one. Coincidences are also forbidden.

One can draw any subcubic caterpillar on a straight line with alternating
leaves. What changes if the branches off a long path are themselves caterpillars?
In our construction one can delete a single path and leave components on at
most 26 vertices each. The placement choices of these small components suffice
to enforce a Boolean computation.
\begin{thm}\label{main}
For a Boolean circuit \(C\) one can construct in polynomial time a tree \(T\) and
a nonnegative integer \(a\) such that
\begin{equation}\label{identity}
      D(T)=2^a\sat(C),
      \qquad \sat(C)=\card{\{u:C(u)=1\}}.
\end{equation}
The tree has maximum degree three, pathwidth two and bandwidth at most 27.
Every vertex of degree two has two neighbours of degree three. There is a
path \(P\) such that the components of \(T-P\) are caterpillars on at most 26
vertices and every vertex of \(T\) has distance at most 14 from \(P\).
\end{thm}

A \emph{path decomposition} consists of a sequence of vertex sets, or bags,
covering every vertex and containing both endpoints of every edge in some bag.
The bags containing each fixed vertex must form an interval. Its width is the
largest bag size minus one. Pathwidth is the least such width. Bandwidth is
the minimum, over bijective numberings by \(1,\ldots,N\), of the maximum
difference between the numbers at the endpoints of an edge.

\begin{cor}\label{complex}
Recognition of induced grid drawings is \(\np\)-complete on the trees of
Theorem~\ref{main}. Computing \(D\) is \(\sharpP\)-complete under polynomial-time
metric reductions. Its hardness holds even if \(D(T)>0\) is promised.
\end{cor}
\begin{proof}
A connected graph on \(N\) vertices has all rooted images in
\([1-N,N-1]^2\). A fixed-width encoding with one representation for each integer
gives one certificate per drawing, checked by examining all pairs. These
are the upper bounds for the unrestricted connected-input problems.
For the underlying complexity classes see Cook \cite{Cook} and Valiant
\cite{Valiant}. To make the counting convention explicit, a polynomial-time
verifier on a fixed instance \(w\) uses a binary witness of a fixed polynomial
length. Unroll its deterministic computation for the polynomial time bound,
keeping halting configurations unchanged. Each successive configuration is a
Boolean circuit of polynomial size in the previous configuration, with \(w\)
hardwired. Only the witness bits are free. Thus the accepted input strings of
this circuit are exactly the accepted witnesses, with no multiplicity for
internal gate values. This gives both decision and counting hardness for
circuits. Membership follows by evaluating the circuit.
A metric reduction makes one query and uses polynomial-time postprocessing.
Equation~\eqref{identity} gives the answer by division. For the promise, add a bit
\(b\) and accept \((b,u)\) exactly if \(b=1\) and \(C(u)=1\), or \(b=0\) and every
bit of \(u\) is zero. Divide by the factor for this circuit and subtract one.
\end{proof}

\paragraph{Related work.}
In ordinary partial grid recognition only the forward implication in the
drawing condition is imposed. Gregori \cite{Gregori} studied ordinary embeddings
of binary trees. De S\'a et al.\ \cite[Theorem 8 in the preprint]{Sa} prove
ordinary recognition hard even for trees with degrees restricted to \(1,3\).
Gupta, Sa'ar and Zehavi \cite[Definition 2.4 and Theorem 1.7 in the preprint]{GSZ}
obtain the pathwidth-two threshold for ordinary tree embeddings. Their
introductory footnote explicitly distinguishes the induced convention. An
ordinary drawing may realize a nonedge by two neighbouring grid points. Such
a placement can change both recognition and the number of witnesses.
For instance, join two vertices and attach two leaves to one and three
to the other. This tree has an ordinary drawing with a horizontal middle
edge. Any induced drawing would have to use a common vertical direction
at its two ends, creating an unwanted edge between leaves.

Damaschke \cite[Section 3, Theorem 1]{D} gives a subexponential ordinary-layout
recognition algorithm using sparse grid lines. Section~\ref{alg} uses a
canonical residue class of columns to count induced drawings without multiple
counting. Our hardness proof starts directly from a circuit. In particular it
can balance the number of extensions for different local truth assignments.

\section{Routing Boolean constraints}\label{route}
We first make a finite diagram on an auxiliary square lattice. Only listed
constraints are enforced. Being neighbours in this auxiliary lattice alone
places no requirement on two bits.

\begin{lem}\label{tiles}
A circuit with \(s\) gates, inputs and wires admits a polynomial-time translation
into bits on lattice sites in an \(O(s)\)-by-\(O(s)\) box. The permitted relations
are equality along a unit edge, a prescribed common bit on both endpoints of a
unit edge, and a gate on three sites given by
\begin{equation}\label{locgate}
      z_{i,j}=\nand(x_{i,j+1},y_{i+1,j}).
\end{equation}
The output sites of distinct gates have Manhattan distance at least 20.
A gate edge carries no wire relation and no edge carries two wire relations.
Satisfying assignments correspond bijectively to accepting input strings.
\end{lem}
\begin{proof}
Use the fixed basis NAND and binary copies, retaining even unused inputs.
Constants and the requirement that the circuit output be one can be enforced by
terminal edges with both bits prescribed. Copy nodes simply use equality along
the incident wires. Provide disjoint boxes for the nodes along the top of a
rectangle, a distinct column for each port, and a distinct horizontal track
for each wire. Route each wire down from both ports to its track. There are
only ordinary transverse crossings, apart from bends and endpoints, and this
uses linear length in both directions on a coarse mesh.

At a crossing let \(p,q\) enter from west and north. Set \(t=p\oplus q\).
Send \(t\oplus q\) east and \(t\oplus p\) south. The first XOR is at the centre.
Copies of \(q\) and \(p\) reach the east and south gates along the northeast
and southwest sides, respectively. The output of the central gate splits
toward those two gates. Other incoming port pairs are handled by symmetry.
The local relation copies opposite terminal bits and has a unique internal
extension for each input pair. This local assertion works even if the
replacement introduces a directed dependency cycle. Indeed contracting each
box recovers the original wire values and, conversely, these values uniquely
fill all the boxes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.8cm,thick,draw=navy,>=Stealth,
  gat/.style={draw=teal,fill=white,rounded corners=2pt,inner sep=3pt,font=\small\sffamily},
  dot/.style={circle,fill=navy,inner sep=1.7pt}]
\node[gat] (t) at (0,0) {XOR};
\node[gat] (e) at (2.5,0) {XOR};
\node[gat] (s) at (0,-1.85) {XOR};
\node[dot] (p) at (-1.55,0) {};
\node[dot] (q) at (0,1.45) {};
\node[dot] (d) at (.78,-.58) {};
\draw[->] (-2.3,0) node[left] {$p$} -- (p) -- (t);
\draw[->] (0,2.05) node[above] {$q$} -- (q) -- (t);
\draw[->] (p) |- (s);
\draw[->] (q) -| (e);
\draw[->] (t) -- (d) node[midway,below left] {\scriptsize$t$};
\draw[->] (d) -| (e);
\draw[->] (d) |- (s);
\draw[->] (e) -- (3.35,0) node[right] {$p$};
\draw[->] (s) -- (0,-2.55) node[below] {$q$};
\begin{scope}[shift={(8,0)}]
\node[dot] (x) at (-1.85,1.55) {};
\node[dot] (y) at (1.85,1.55) {};
\node[gat] (a) at (0,1.05) {NAND};
\node[dot] (b) at (0,.25) {};
\node[gat] (u) at (-1.85,-.5) {NAND};
\node[gat] (v) at (1.85,-.5) {NAND};
\node[gat] (o) at (0,-1.95) {NAND};
\draw[->] (x) node[above] {$p$} -- (a);
\draw[->] (y) node[above] {$q$} -- (a);
\draw[->] (a) -- (b);
\draw[->] (b) -- (u);\draw[->] (b) -- (v);
\draw[->] (x) -- (u);\draw[->] (y) -- (v);
\draw[->] (u) -- (o);\draw[->] (v) -- (o);
\draw[->] (o) -- (0,-2.63) node[below] {$p\oplus q$};
\end{scope}
\end{tikzpicture}
\caption{A crossing with a unique internal extension (left) and a planar
implementation of each XOR (right). Filled dots copy a bit.}
\label{xorfig}
\end{figure}

For XOR use \(v=\nand(p,q)\), \(a=\nand(p,v)\), \(b=\nand(q,v)\)
and output \(\nand(a,b)\). The planar layouts are shown in Figure~\ref{xorfig}.
They reduce the list of local routing tasks to finitely many tiles with
fixed cyclic orders of the ports.

For clarity, a NAND tile can always use the orientation in~\eqref{locgate}.
Reserve a small square around its output. Lead the upper input north,
the right input east and the output south. Swapping the input names allows
either cyclic order of the three ports. Connect the exits to the surrounding
ports by disjoint polygonal arcs in the annulus. At a copy node use three
different lattice directions. Away from such small squares the finitely many
arcs of a tile have disjoint open tubes. On a sufficiently fine mesh each tube
contains a lattice path between its prescribed exits. For example, follow
successive mesh squares met by the arc after perturbing it away from corners,
walk along their edges inside the tube, and erase loops. Use a common mesh for
all tile boundaries and joining ports. Inside the reserved square the three
straight exits start at the required unit triple on the final mesh. Thus
refinement changes the lengths of the exits while preserving the unit triple.

All templates are fixed in advance. One can enlarge the common scale to
separate gate sites by at least 20, including across tile boundaries. Equivalently
these finite templates can be found by a fixed exhaustive search over disjoint
lattice paths with the stated terminal conditions. No scale depends on \(s\).
All introduced wire bits are then forced by the incoming values.
\end{proof}

\section{Straight runs with independent choices}\label{geometry}
We now work in the actual drawing lattice. All paths and leaves introduced
as branches have new vertices, apart from their attachment point. A vertex
of degree three is called trivalent.

\begin{lem}\label{straight}
If two trivalent vertices of a tree are adjacent in an induced drawing,
both ends of that edge have an occupied straight continuation. The other
neighbours are on opposite sides of the edge. Every path of trivalent
vertices is straight, and its lateral neighbours alternate sides.
\end{lem}
\begin{proof}
Put the edge horizontally. Each end must use two of the three remaining
directions. If the same vertical direction is used at both ends, the new
points touch, completing a four-cycle. Hence each end uses the forward
continuation and exactly one of the two vertical directions. If two
trivalent neighbours of a trivalent vertex were perpendicular, the required
continuations would demand four edges there. Alternation follows from
the first assertion.
\end{proof}

On a trivalent run we normally put a leaf at the unused direction of each
internal vertex. A \emph{post} of length \(L\) replaces such a leaf by a path
of \(L\) edges from the attachment, with an extra leaf at each depth
\(2,\ldots,L-1\). Its first vertex has degree two. At the last trivalent vertex
there are two labelled leaves. The prescribed depth refers to the axial
position of a point, allowing the two final labels to interchange.

\begin{lem}\label{post}
Suppose the main path has two aligned steps on either side of an attachment.
A post of length \(L\ge5\) must occupy its entire perpendicular axial segment
on the prescribed side. Before checking contacts with other branches, its
remaining choices are a sign for the alternating side leaves and the
permutation of the final two labels.
\end{lem}
\begin{proof}
Place the attachment at \((0,0)\) and its first neighbour at \((0,1)\).
A turn to \((\pm1,1)\) touches \((\pm1,0)\), forcing \((0,2)\). The trivalent
run beginning there is straight. If it goes right, its next two points
are \((1,2),(2,2)\). At the former, the lateral neighbour cannot be \((1,1)\)
because of \((1,0)\). It is therefore \((1,3)\), forcing \((2,1)\) at the
next position. That point touches \((2,0)\). The left turn fails by reflection.
Lemma~\ref{straight} supplies the final axial position and the alternating
sides. Both signs fit next to the bare main path.
\end{proof}

Only the two aligned main-path steps on each side were used. A degree-two
vertex is allowed there. The same argument forces the initial direction
of a longer attached path if its vertices at depths two through four are
trivalent, with a trivalent continuation beyond depth four.

\subsection{A joint}
Let \(q\) be a degree-two vertex between two trivalent runs of length at least
eight vertices each. Number their vertices \(1,2,\ldots\) on each side
outwards from \(q\). Replace the leaves at positions 3 and 6 on each side
by posts of length 8. The basic joint has ordinary leaves at the remaining
positions. Later two additional posts may occur at positions 2.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.39,thick,draw=navy]
\foreach \off/\phase in {0/1,19/-1}{
\begin{scope}[shift={(\off,0)}]
\draw (-8.4,0)--(8.4,0);
\foreach \i in {-8,...,8}{
\ifnum\i=0
  \draw[fill=white,draw=rust,line width=1.4pt] (0,0) circle (.24);
\else
  \pgfmathtruncatemacro{\s}{(mod(abs(\i),2)==0 ? 1 : -1)*(\i<0 ? 1 : \phase)}
  \pgfmathtruncatemacro{\k}{abs(\i)}
  \ifnum\k=3 \def\height{8}\else\ifnum\k=6 \def\height{8}\else\def\height{1}\fi\fi
  \ifnum\height=8
    \draw[teal] (\i,0)--(\i,8*\s);
    \foreach \j in {2,...,7}{
      \pgfmathtruncatemacro{\t}{mod(\j,2)==0 ? 1 : -1}
      \draw[teal] (\i,\s*\j) -- ++(\t,0);
      \fill[teal] (\i+\t,\s*\j) circle(.10);
    }
    \fill[teal] (\i,\s*8) circle(.13);
  \else
    \draw (\i,0)--(\i,\s);
    \fill[navy] (\i,\s) circle(.11);
  \fi
  \fill[navy] (\i,0) circle(.13);
\fi}
\node[rust] at (0,1.2) {\small$q$};
\end{scope}}
\node[font=\small\sffamily] at (0,-9.1) {Equal signs};
\node[font=\small\sffamily] at (19,-9.1) {Opposite signs};
\end{tikzpicture}
\caption{The two sides of a joint are collinear. The left side stays fixed
while the alternating choice on the right changes. Side leaves along each
post are shown with one possible sign.}
\label{jointfig}
\end{figure}

\begin{lem}\label{joint}
The two trivalent runs and \(q\) occur on one line in their path order.
All four combinations of alternating signs are possible at a basic joint.
For any one combination its four posts admit \(4^4\) labelled choices once
the line and order are fixed. The straightness conclusion also holds in the
presence of additional posts at positions 2.
\end{lem}
\begin{proof}
Take \(q\) as origin. On either arm let \(u\) be the first step and \(d\)
the direction of the subsequent trivalent run. Position \(i\) is at
\(u+(i-1)d\), with \(u=d\) or \(u\perp d\). In the latter case the backward
continuation at position 1 is an extra leaf, and \(q\) is its lateral neighbour.
Relative to \(i d\) the longitudinal offset is \(0\) or \(-1\) and the transverse
offset has absolute value at most one.

The posts at 3 and 6 point to opposite sides. Lemma~\ref{post} applies since
positions 1 through 8 are aligned. If both runs point the same way, their
transverse separation is at most two. They either overlap or a post meets
the other run, with longitudinal indices differing by at most one.
If the directions are perpendicular, take them as the two positive axes.
On each run select the post pointing along the other positive axis.
The distances to their intersection are between 1 and 8, since each post
index is 3 or 6 and either origin has coordinate offsets at most one.
The posts would intersect.

Orient the remaining two directions west and east. If only one first step
is lateral, its backward continuation touches the opposite first vertex.
If both are lateral, injectivity and reflection allow us to take the first
points to be \((0,1)\) on the left and \((0,-1)\) on the right.
Now \(q\) is south of the left first vertex. Alternation forces the left
post at \((-2,1)\) to go down. Its second point \((-2,-1)\) touches the
right backward continuation \((-1,-1)\). This proves straightness.

With a straight joint the nearest lateral leaves on opposite arms are at
least two apart. Each post has half-width one only from depth two, with
ordinary leaves on the same side at least two attachment positions away.
The posts on one arm face opposite sides, and the post bases on distinct
arms are at least six apart. Hence each post has two free signs and two
terminal labellings. This proves the count.
\end{proof}

\section{Placing all bits on a single tree}\label{rows}
For a site \((i,j)\) from Lemma~\ref{tiles} put \(r=i+j-r_0\), \(c=i-j\)
where \(r_0\) is the least site sum. Its centre is \(X=200(c+C_0)\), for
a common integer offset making the smallest centre 400. The number of
data rows is \(R\), indexed by \(0,\ldots,R-1\). Fill gaps between consecutive
centres along each row in steps of 400 with unconstrained bits, since \(c\)
has fixed parity in a row. Give each empty row one bit of the appropriate
parity, keeping all centres at least 400 and within the same linear bound. If necessary append such
a row to make \(R\) positive and even. Let \(M\) be the total number of sites
and \(b\) the number of added bits. A constant instance can be given a
prescribed edge.

The following coordinates describe lengths and attachments of an abstract
tree. Their necessity in every drawing will be proved. Put
\[
 B=\max X+240,\qquad Y=24(R+1).
\]
Use \(R+2\) lines, each a path of length \(B\), with intended ordinates
\(24j\), \(0\le j\le R+1\). The two outside lines are called guards.
Data row \(r\) is line \(r+1\). Join consecutive lines \(j,j+1\) by a
connector of length 24 at their left ends for even \(j\) and at their
right ends for odd \(j\). Extend each connector nine steps past both
attachments. Its internal vertices receive one extra leaf each except at
the attachments, where the third edge leads into a row.
The root is the left end of line 0.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.04cm,y=.70cm,>=Stealth,thick]
\foreach \j in {0,...,5}{
 \ifnum\j=0\def\col{teal}\else\ifnum\j=5\def\col{teal}\else\def\col{navy}\fi\fi
 \draw[\col,line width=1.3pt] (0,\j)--(9,\j);
}
\foreach \j/\x in {0/0,1/9,2/0,3/9,4/0}{
 \draw[navy,line width=1.3pt] (\x,\j-.32)--(\x,\j+1.32);
 \foreach \y in {0,1}{\fill[navy] (\x,\j+\y) circle(1.6pt);}
}
\foreach \j/\x in {1/1,1/4,1/7,2/2.5,2/5.5,3/1,3/4,3/7,4/2.5,4/5.5}
  \draw[rust,fill=white] (\x,\j) circle(2.4pt);
\foreach \j in {0,5}\node[right,teal,font=\sffamily\small] at (9.18,\j) {guard};
\foreach \j in {1,...,4}\node[left,font=\small] at (-.25,\j) {row \the\numexpr\j-1\relax};
\draw[<->,teal] (0,-.7)--node[fill=white] {$B$} (9,-.7);
\draw[<->,teal] (9.45,2)--node[right] {$24$} (9.45,3);
\end{tikzpicture}
\caption{The path through four data rows and two guards. Open circles
indicate joints. The drawing suppresses posts and leaves and compresses
horizontal lengths. Each connector extends beyond its two rows.}
\label{rowsfig}
\end{figure}

On a data row the vertices at abscissae \(1,B-1\) have degree two.
For \(2\le x\le B-2\) add one leaf, subject to the joint and test
replacements. Both guards are attached on the left since \(R\) is even.
Their first vertex after the attachment has degree two, and their vertices
at indices \(2,\ldots,B-1\) get leaves. For each centre \(X\) on a data row
make a joint at \(X-200\) by removing its extra leaf and installing the
four posts in Section~\ref{geometry}. The run after this joint extends up
to the next joint or the right end. It represents the bit at \(X\).
The run before the first joint is a prefix.

\begin{lem}\label{forced}
In every induced drawing, up to a grid isometry all line and connector
positions are as prescribed, allowing terminal leaf interchanges. Before
installing the logical tests the signs of the bit runs can be set independently.
\end{lem}
\begin{proof}
Lemma~\ref{straight} forces each connector straight. Lemma~\ref{post}
forces both incident lines to start perpendicularly. They leave on the
same side by the even separation. The first joint is at least 200 steps
from the left, the last at least 440 from the right, and consecutive joints
are 400 apart. Lemma~\ref{joint} applies at each joint. Consequently every
data row goes straight between connectors. A guard has the same axial
extent up to its leaf interchange. Choose the first connector upwards and
the guards' horizontal direction to the right. Each next connector must be
perpendicular to the preceding line. A reversal of its vertical direction
would put the next line at the ordinate of the line two steps earlier.
The alternating ends and equal lengths would make their occupied interiors
coincide. Thus every step is upwards. At either end the first lateral leaf
of a line is at depth two. It clears the alternating connector leaves by
the same distance check as in Lemma~\ref{joint}. The independent signs
on successive runs are therefore unrestricted.
\end{proof}

The \emph{physical bit} on a run is 1 if the lateral neighbour at an even
abscissa points up and 0 if it points down. The direction reverses at odd
abscissae. At each of the two upper input sites of~\eqref{locgate} encode
the complement of the logical bit. At all other sites encode the logical
bit directly. These conventions are consistent since the triples are
disjoint. Translate wire constraints to physical bits at their two ends,
complementing either end as required.

\section{Implementing and balancing a NAND gate}\label{tests}
A test replaces leaves by posts. A post is \emph{active} when it points
towards the partner row. At an even abscissa the physical bit for activation
is 1 below and 0 above. At an odd abscissa these values reverse.

\paragraph{Forbidding a pair.}
Adjacent sites have centres 200 apart on consecutive rows. Both bit runs
contain all integer positions strictly between these centres. In a slot beginning
at an even integer \(t\), choose one position from \(\{t,t+1\}\) on each
row by the parity required for the target pair. Install length-14 posts.
If both activate, the axes coincide or are one apart over a common range
of heights. If either is inactive, a gap of at least ten separates them.
Thus a wire equality, possibly complemented at an endpoint, costs two tests
and a prescribed pair costs three.

\paragraph{Halving the number of choices.}
For a target pair of \emph{equal physical bits}, take the lower position
\(u\in\{t,t+1\}\) and the upper position \(u+3\). These opposite parities
allow the same activating bit. Use length-14 posts again. If both activate,
their lateral leaves coexist at heights 11, 12 and 13 measured from the
lower row. The two sign patterns have the same horizontal direction at
every common height or differ at every common height. In the second case
they point towards each other at one of two consecutive heights, producing
a forbidden contact. In the first case no two leaves face inwards at the
same height. Leaves at different heights are separated by at least two
in Manhattan distance, and a leaf is at least two from the other axis.
Exactly two of the four sign pairs survive. All four survive if either
post is inactive.

\paragraph{Testing three bits.}
Put the output \(z\) at centre \(X\) on the lower row and its inputs \(x,y\)
at \(X-200,X+200\) above. A length-13 post at \(X\) below faces two
length-12 posts at \(X-2,X+2\) above, one on either side of a joint.
All three posts are active at logical value 1 by the input complementation.

\begin{lem}\label{three}
The number of triples of alternating post signs in the three-bit test is
\[
  \tau(x,y,z)=
  \begin{cases}
    0 & x=y=z=1,\\
    2 & z=1,\ x+y=1,\\
    8 & \text{otherwise}.
  \end{cases}
\]
\end{lem}
\begin{proof}
For \(z=1\) the output post has a lateral leaf at height 12 and an axial
tip at height 13. Each active input has an axial tip at 12 and a lateral
leaf at 13. An active input requires both the output leaf and its own leaf
to point away from the other shaft. With two active inputs this is
impossible. With one active input two signs are fixed and one is free.
The requirements suffice. The two inputs have axes four apart, and a
point at height 11 or 14 has horizontal distance at least one from an
opposing tip one level away. When \(z=0\) the output post projects outside
the gap. The same separation holds for an inactive input.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.54cm,y=.55cm,line cap=round]
\foreach \off/\sgn/\title in {0/-1/Contact,10/1/Clear}{
\begin{scope}[shift={(\off,0)}]
  \draw[faint,step=1] (-3.5,0) grid (3.5,5);
  \foreach \j in {2,3}{
    \node[left,navy] at (-3.62,\j) {\scriptsize\the\numexpr\j+10\relax};
  }
  \draw[line width=1.4pt,teal] (-2,2)--(-2,5.35);
  \foreach \j in {3,...,5}{
    \pgfmathtruncatemacro{\z}{mod(\j,2)==0 ? 1 : -1}
    \draw[teal,thick] (-2,\j)--++(\z,0);
    \fill[teal] (-2+\z,\j) circle(2.3pt);
  }
  \foreach \j in {2,...,5} \fill[teal] (-2,\j) circle(2.3pt);
  \draw[line width=1.4pt,navy] (0,-.35)--(0,3);
  \foreach \j in {0,...,2}{
    \pgfmathtruncatemacro{\z}{mod(\j,2)==0 ? \sgn : -\sgn}
    \draw[navy,thick] (0,\j)--++(\z,0);
    \fill[navy] (\z,\j) circle(2.3pt);
  }
  \foreach \j in {0,...,3} \fill[navy] (0,\j) circle(2.3pt);
  \node[teal] at (-2,5.95) {\small \(x=1\)};
  \node[navy] at (2,5.95) {\small \(y=0\)};
  \node[navy] at (0,-.94) {\small \(z=1\)};
  \node[font=\small\sffamily] at (0,-1.85) {\title};
\end{scope}}
\draw[line width=1.25pt,dashed,rust] (-2,2)--(-1,2);
\draw[rust] (-1.5,2) ellipse (.83 and .36);
\end{tikzpicture}
\caption{A close-up of the three-bit test with logical values \(101\).
The inactive input \(y\) lies outside the window. On the left, two
unrelated points are one lattice step apart. Flipping the lower sign
removes that contact. The figure shows heights 10 through 15.}
\label{zoom}
\end{figure}

\paragraph{Correcting multiplicity.}
The three-bit test excludes \(111\). Forbid the logical pairs
\((x,z)=(0,0)\) and \((y,z)=(0,0)\) to enforce \(z=\nand(x,y)\).
An ordinary exclusion test contributes four unrestricted sign choices
on every allowed assignment. The three-bit test still distinguishes
the four allowed assignments. Add two halving tests for \((x,z)=(0,1)\),
two for \((y,z)=(0,1)\), and four for \((x,z)=(1,0)\).
The upper bit is complemented, so all these targets use equal physical bits.
The exponent of the loss from an unrestricted count, on the four legal
triples, is
\begin{equation}\label{cost}
  2\ind{z=1,\ x+y=1}+2\ind{x=0,\ z=1}
       +2\ind{y=0,\ z=1}+4\ind{x=1,\ z=0}=4 .
\end{equation}
Here brackets denote truth indicators.

\begin{center}
\begin{tabular}{@{}cccrrr@{}}
\toprule
\(x\)&\(y\)&\(z\)&\(\tau\)&Active halving pairs&Allowed signs\\
\midrule
0&0&1&8&4&\(2^{19}\)\\
0&1&1&2&2&\(2^{19}\)\\
1&0&1&2&2&\(2^{19}\)\\
1&1&0&8&4&\(2^{19}\)\\
\bottomrule
\end{tabular}
\end{center}
There are \(3+2\cdot2+2\cdot8=23\) test posts, excluding the ordinary
joint posts. Each valid triple therefore has \(2^{23-4}=2^{19}\) choices
of their signs. Terminal label swaps are counted separately.

\section{Isolation of the tests and proof of the reduction}\label{assembly}
For a pair test let \(m\) be the midpoint of the horizontal centres and
let \(r\) be the lower data row. Call \((r,r+1)\) its layer. At fixed
\(r,m\), the parity of the auxiliary column determines which centre is
lower, so there is only one edge. Number its tests starting at zero.
The most crowded edge uses one exclusion and six halving tests. Set
\begin{equation}\label{slot}
    t=m-80+8\bigl(7(r\bmod 3)+j\bigr),\qquad 0\le j\le6 .
\end{equation}
These abscissae are even. The period three ensures that a post projecting
away from one gap cannot interfere with a test assigned to another gap.

\begin{lem}\label{clear}
All restrictions on post signs and bit values from contacts between
different branches are precisely those in Section~\ref{tests}.
\end{lem}
\begin{proof}
A joint without test posts extends at most seven horizontally and eight
vertically. A test extends at most 14 vertically from its own row. Thus a
test and a joint based on different rows have a vertical gap at least two.
The same bound applies to ordinary leaves on other rows. The first and
last joints are far from the connectors as in Lemma~\ref{forced}. The
connectors on one side have a gap of at least \(24-18=6\), including their
extensions. They have lateral extent one and miss any nonincident row
by at least 15 vertically. Tests on nonincident rows also stay far from
the side columns by the horizontal bounds below.

A pair test lies horizontally in \([t-1,t+5]\), hence within 85 of \(m\).
Since \(m\equiv100\pmod {200}\), this strip stays at least 15 from every
multiple of 200. It is contained in the overlap of the two site intervals.
Different midpoints are at least 200 apart. For the same midpoint and
layers differing by at most two, distinct tests have their \(t\)'s at
least eight apart. This leaves a horizontal gap of at least two.
For layers differing by at least three, the closest participating rows
are at least 48 apart. The two length-14 posts cannot approach each other.

A three-bit test stays within three horizontally of its lower centre. At
different centres the separation is ample. With identical centres the
layer difference is at least 20 by Lemma~\ref{tiles}, since for fixed
\(i-j\) the change in \(i+j\) is the lattice distance. At the upper joint,
posts at distances 2 and 3 on one side of the joint face opposite ways.
The post at distance 6 is four units from the one at distance 2. Posts
of this group facing into the same half-plane have axes at least four
apart and half-width one. The lower post axis has horizontal distance at least 200
from the nearest joint on its row.

Finally, on a single run, an ordinary leaf facing the same way as a post
is at least two attachment positions away. At depth one a post occupies
only its axis. Its side leaf at depth two is still at least two steps
from that ordinary leaf. Across a joint, ordinary position-1 leaves have
horizontal separation two, and a post at position 2 on the opposite run
is at least three attachment positions away. These checks include all
fork labellings, which have the same occupied sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The lines and their joining connector segments form a single path.
Every addition is a tree meeting the previous graph at one point. A
degree-two vertex is a first step of a row from a connector, a first step
of a post, or a joint. Its neighbours are trivalent.

Write \(g\) for the number of NAND relations after routing and \(h\) for
the number of forbidden-pair tests, including those belonging to gates.
There are \(8g\) halving tests. The total post count is
\[
                 p=4M+2h+16g+3g.
\]
By Lemmas~\ref{forced} and~\ref{clear}, the circuit assignment and the
following choices parametrize the entire set of drawings. The first
connector has four axial directions and two sides for its rows. The
\(R+1\) connectors have two independent terminal swaps each. Each guard
has a sign and a terminal swap. Every data row has one prefix sign and
has no terminal swap at its right connector. There are \(b\) free filler
bits. All remaining bit values are determined by the accepting input.
Each post has a sign and a terminal swap. The only reductions of the
sign count on a valid assignment are the factors \(2^{-4}\) per gate
in~\eqref{cost}. Thus
\begin{align}
 D(T)&=8\cdot4^{R+1}\cdot4^2\cdot2^R\cdot 2^b\cdot4^p\cdot 2^{-4g}
                   \sat(C),\notag\\
 a&=9+3R+b+2p-4g.\label{exp}
\end{align}
Each parameter can be read back from a labelled drawing. The forward
check of all contacts is Lemma~\ref{clear}, and the reverse direction
uses the forced lines and the necessary post directions. This proves
the identity, including the case in which no assignment works.

Take \(P\) to run from the free end of the first guard to the free end
of the last guard, following the rows and their joining segments.
Each component off \(P\) is a leaf, a connector extension with leaves,
or a post with leaves. These are caterpillars. A length-\(L\) post
contributes \(2L-2\le26\) vertices, all within distance 14 of \(P\).
The connector extensions have length nine and at most 17 vertices.
Number the path vertices in order and put the component attached to a
vertex immediately after it. There is at most one such component since
the degree is at most three and the endpoints are leaves. The difference
of the numbers on an edge is at most 27.

A caterpillar has pathwidth at most one by processing its path edges in
order and inserting a bag for each pendant edge at its attachment. Adding
the attachment vertex of \(P\) to every bag for a component, in path order,
and interleaving the two-vertex bags for the edges of \(P\), gives width
at most two. At a joint post base three neighbours are nonleaves, so
the tree is not a caterpillar. Proposition~\ref{easy} below proves that
its pathwidth is two. The dimensions, the number of tests and the tree
size are polynomial in \(s\).
\end{proof}

\begin{prop}\label{easy}
Recognition on trees of pathwidth at most one is linear-time.
\end{prop}
\begin{proof}
Deleting the leaves of a tree of pathwidth at most one leaves a path,
a single vertex or nothing. Otherwise there is a vertex \(v\) with three
nonleaf neighbours \(a,b,c\). Take bags for \(va,vb,vc\) in this order
after relabelling. The neighbour \(b\) has an edge to some \(w\ne v\).
A bag for \(bw\) cannot lie between the outer two bags as \(v\) is
present throughout. If outside, the interval of \(b\) crosses one of the
outer bags, which already has two other vertices. Thus these trees are
exactly the caterpillars.

Degree above four is impossible. A vertex of degree four cannot be
adjacent to a vertex of degree at least three, by the unit-square
obstruction of Lemma~\ref{straight}. Otherwise put the nonleaf path
horizontally and use the outward axial direction for one leaf at each
end. Use both lateral directions at degree four and alternate signs on
each consecutive run of degree-three vertices. This gives no extra contacts.
A singleton spine gives a star, and the one- and two-vertex trees are
immediate.
\end{proof}

\section{Convex images at one common minimum order}\label{host}
The flatness of the two guard rows has a useful consequence for embeddings
in the alternating sign matrix poset. We specify the coordinates so that
the statement is independent of conventions for ordering or naming the
four axes. We use Kogiso's coordinates \cite[Section 7.2, equation (8)]{K}
for the tetrahedral model associated with alternating sign matrices
\cite[Proposition 5.2 in the preprint]{Striker}. The two-level correspondence below was also used in our
preliminary work on convex embeddings in transfer posets. We include
its proof for completeness.

For \(n\ge2\) let \(\Pi_n\) consist of nonnegative integer quadruples
\((a,b,c,d)\) of sum \(n-2\). Moving up decreases \(a,d\) weakly and
increases \(b,c\) weakly. Rank is \(b+c\), and a cover transfers one unit
from \(a\) or \(d\) to \(b\) or \(c\). Indeed a larger positive rank difference
can be split by pairing one available decrease with one available increase.
An order embedding is convex if its image contains the interval between
every two of its comparable elements.

Colour the tree of Theorem~\ref{main} by parity of distance from the root.
Let \(Q\) be the height-two order with all edges oriented from colour 0
to colour 1 and let \(E_n(Q)\) count its labelled convex embeddings in
\(\Pi_n\).

\begin{lem}\label{coordinates}
For any connected two-level order with an edge, normalize its cover graph
drawings by putting a lower vertex at zero. On a rooted induced drawing
write \(e=0,1\) for the levels and put \(S=x+y,\ U=x-y\) at a point \((x,y)\).
Its least possible host order is \(W+2\), where
\begin{equation}\label{formula}
 2W=\max(S+e)-\min(S-e)+\max(U-e)-\min(U+e).
\end{equation}
For each \(r\ge0\), the number of corresponding embeddings at order
\(W+2+r\) is \(\binom{r+3}{3}\).
\end{lem}
\begin{proof}
Convexity takes covers to covers. Connectedness then puts the images on two
successive ranks. Use \(S=2a+e,\ U=2b-e\), and set
\((x,y)=((S+U)/2,(S-U)/2)\). These integers determine the quadruple
on the two ranks, since their parity data determine the level and \(a,b\)
then determine \(c,d\). A cross-level pair is a cover exactly if each of
\(S,U\) changes by \(1\) or \(-1\), which gives exactly the four unit grid steps.
Order reflection thus gives inducedness. Translate to root the drawing.

Conversely \(S\equiv U\equiv e\pmod2\). Give each vertex the raw coordinates
\begin{equation}\label{raw}
 (a,b,c,d)=\tfrac12(S-e,\ U+e,\ e-U,\ -S-e).
\end{equation}
The sum is zero and \(b+c=e\). On each level the points are distinct and
incomparable. Across the levels the comparison is just the unit-step
condition. Subtract each of the four minima throughout. The common sum
is \(W\) by~\eqref{formula}, and the image is convex since all strict
comparisons are covers. Inverting the forward construction recovers
the same tuples up to four constants. Therefore all embeddings at a
given order result from adding one common nonnegative quadruple to the
normalized image. The minima recover that quadruple uniquely. For
additional sum \(r\) the number of choices is the stated weak-composition
count.
\end{proof}

\begin{thm}\label{least}
For the constructed order put \(n_0=B+Y+11\). Then
\[
 E_n(Q)=\begin{cases}
 0 & n<n_0,\\
 2^a\sat(C)\binom{n-n_0+3}{3} & n\ge n_0 .
 \end{cases}
\]
If a drawing exists, every drawing first fits at \(n_0\).
\end{thm}
\begin{proof}
Take the forced orientation with the first connector pointing up and the
guards to its right. Both guards reach abscissa \(B\) regardless of terminal
swaps. On the left the connectors reach ordinates \(-9,Y+9\) on their axes
and \(-8,Y+8\) at the most distant lateral positions. The right connectors
stay between ordinates 15 and \(Y-15\) with abscissa at most \(B+1\).
The data rows are at least 24 from the guards, and their posts project by
at most 14 vertically and stay within the horizontal interval \([0,B]\).
It follows that
\[
  \min S=-9,\quad \max S=B+Y,\qquad
  \min U=-Y-9,\quad\max U=B .
\]
The bound \(B\ge640\) more than suffices at the left margin. For a function
\(F\) taking values of parity \(e\), both \(F-e\) and \(F+e\) are
nondecreasing functions of the integer \(F\). Each diagonal has one odd
extreme and one even extreme, even on swapping or reversing axes.
In~\eqref{formula} the \(S\)-range gains one and the \(U\)-range loses one.
Consequently \(W=B+Y+9\). Apply Lemma~\ref{coordinates} and~\eqref{identity}.
\end{proof}

\begin{cor}
Recognition of convex embeddability in some \(\Pi_n\), or in the specified
\(\Pi_{n_0}\), is NP-complete on this class. Counting embeddings in a
specified order is \(\sharpP\)-complete under metric reductions, with hardness
even when the given order is promised to be the least possible one.
\end{cor}
\begin{proof}
For a specified order guess the coordinates, check the two successive ranks
and all comparisons. For unbounded order use a rooted drawing certificate
and Lemma~\ref{coordinates}. The reduction and its promised variant follow
from Theorem~\ref{least} and Corollary~\ref{complex}.
\end{proof}

\begin{cor}\label{sets}
The same counting hardness holds for occupied grid subsets up to
translation, and for distinct convex image subsets in the specified host.
Both subset problems on the indicated trees are in \(\sharpP\).
\end{cor}
\begin{proof}
Normalize an occupied set by making both coordinate minima zero. Each
isomorphism to its induced graph gives one rooted drawing by translating
the root to zero. A nonempty finite set has no nonzero translational
symmetry. Therefore there are \(D(T)/|\Aut(T)|\) occupied sets up to
translation. The corresponding divisor for a convex image is the order
of the colour-preserving automorphism group.

For completeness, recursively encode a rooted tree by its root colour
and the sorted multiset of its child encodings. The number of rooted
automorphisms is the product of the child group orders times the factorials
of multiplicities of identical child types, by induction. Multiply by the
number of vertices giving the same rooted encoding as the chosen root
to remove the root by orbit--stabilizer. This takes polynomial time.
Use one colour for ordinary trees. Thus multiplication by the group order
recovers the labelled counts. Conversely, a sorted list of distinct normalized
points with coordinates at most \(N-1\) witnesses a grid subset uniquely.
Test tree isomorphism by the same encodings. For a convex subset use a
sorted list of quadruples, check two successive ranks and test the
coloured cover tree. This gives the counting upper bounds.
\end{proof}

\section{A strip algorithm for exact counting}\label{alg}
\begin{thm}\label{time}
For a connected labelled \(N\)-vertex graph, \(D\) can be computed in
\(2^{O(\sqrt N\log(N+1))}\) time. The distribution of \(W\) for any fixed
two-level assignment can be computed within the same bound. Under sparse
ETH there is no \(2^{o(\sqrt N)}\)-time recognition algorithm even for
the trees of Theorem~\ref{main}.
\end{thm}
\begin{proof}
Reject maximum degree above four and handle \(N=1\) directly. Use the
rooted box \([1-N,N-1]^2\). Set \(k=\lceil\sqrt N\rceil\). Partition
columns by their abscissa modulo \(k\). In every drawing at least one
class contains at most \(\lfloor N/k\rfloor\) vertices. Assign the drawing
to the least such residue \(j\).

For each choice of \(j\), enumerate the precise labelled placement on
its columns, with all other cells in those columns fixed empty. There
are \(N^{O(\sqrt N)}\) choices. Enforce the root condition, injectivity
and all pair conditions on the fixed placements. The remaining strips
have width at most \(k-1\), with no grid edges between strips.

Process strips in order, each row by row and left to right. Retain as a
frontier all fixed vertices and all occupied processed cells with an
unprocessed grid neighbour. Apart from fixed vertices only the current
and preceding row of one strip can contribute. Store the frontier
placement, the set of used labels, and the \(k\) occupancy totals by
column residue. Start the totals with the fixed placements.

At a new cell try vacancy or one unused label, respecting the root rule.
For a new label require correct adjacencies and nonadjacencies to the
frontier and no graph edge to a forgotten label. When a nonfixed
occupied cell loses its last unprocessed neighbour, reject any edge
from its label to an unused label and forget the cell. Merge identical
states by adding counts. The only unknown future incidences at a step
are with the frontier or with other future vertices, which proves the
recurrence by induction over the cells.

For a fixed frontier label set \(F\), no graph edge joins a forgotten
vertex to an unused one. Forgotten labels thus form a union of components
of \(G-F\). There are at most \(1+4|F|\) components by connectedness and
the degree bound, giving only \(2^{O(\sqrt N)}\) choices. The other
state data have \(N^{O(\sqrt N)}\) possibilities, and the counts have
\(O(N\log(N+1))\) bits. Accept only with all labels used and the chosen
\(j\) equal to the first qualifying residue in the final counters.
This removes all double counting. Tracking the four minima
in~\eqref{raw} costs a polynomial factor and gives the distribution by
Lemma~\ref{coordinates}.

For the conditional statement assume that, for some constant \(c\),
3-SAT with \(n\) variables and at most \(cn\) clauses admits no
\(2^{o(n)}\)-time decision algorithm. Such a formula has a circuit with
\(O(n)\) gates and wires including copies. Lemma~\ref{tiles} yields
\(O(n)\) rows and columns after rotation and rescaling. The construction
then gives \(N=O(n^2)\), since every joint and test has constant size.
The claimed faster recognition algorithm would contradict the assumption.
The same contradiction applies to exact counting under the positive
promise via the extra accepting input of Corollary~\ref{complex}.
\end{proof}

\section{Verification and open questions}\label{verify}
\paragraph{Formal checks.}
The accompanying Lean 4.28.0 sources prove selected geometric, arithmetic and counting lemmas. The file \texttt{Audit.lean} lists 35 results with their axiom
dependencies. Verification used the Lean kernel, including a fresh replay
of the imports. There are no proof placeholders or extra axioms. The
formal claims have the following scope.
\begin{itemize}
\item \texttt{Grid} and \texttt{Joint} check point-set separations for the
specified post lengths, local trivalent configurations and the straight
joint implication for normalized arm cores. The joint check assumes the
two straight runs and the indicated axial post segments.
\item \texttt{Balance} proves \texttt{exact\_weight} for the product of the
23 test-post factors, equal to \(2^{19}\) on each NAND triple and zero
otherwise. It proves the product and sum identities for finite tables of
these factors, and checks the XOR identities.
\item \texttt{Separation} checks integer inequalities used in the slot and
layer arguments. \texttt{Host} checks the inverse coordinates, cross-level
comparisons and the arithmetic of the diagonal extrema under the stated
coordinate bounds.
\end{itemize}
Section~\ref{assembly} combines the local counts and separation arguments
to establish the global correspondence in Theorem~\ref{main}.
Section~\ref{alg} gives the proof of the algorithm and its running time.

\paragraph{Computational checks.}
We ran four reproducible programs.
\texttt{joint.js} tests the basic joint before terminal permutations and
finds 16 post-sign choices per pair of run signs. \texttt{local.js} checks
the interactions of a gate together with four joint posts. It gives
\(2^{23}\) sign choices on each valid triple and zero on the others.
The extra factor \(2^4\) compared with \texttt{exact\_weight} is precisely
the four joint signs.

In \texttt{nand.js}, a complete one-gate example has 9,272 vertices,
\(B=1040\), \(Y=72\) and \(n_0=1123\). For each triple the program tests
2,048 choices, varying the three central signs and one sign per halving
pair, fixing the other sign of each pair and sampling remaining signs
deterministically. There are 128 successes for each legal triple and
none otherwise. The experiment uses one prescribed orientation.

Finally \texttt{sweep.js} compares the strip recurrence with a separate
direct search for every labelled graph on one through five vertices
in which each nonempty initial segment induces a connected graph.
The counts agree on all 341 inputs, of which 58 have a drawing.

\paragraph{Open questions.}
The recognition threshold leaves open the complexity of counting on
caterpillars. The logarithmic gap between the exponent in
Theorem~\ref{time} and the conditional lower bound also merits further
study.

\paragraph{Contributions and use of AI.}
Mingon Kim directed the project, set the research goal and requested
the development and verification of the results. OpenAI Codex (GPT-6)
developed the construction and proofs, drafted the manuscript, wrote the
Lean and JavaScript programs, and carried out the internal checks.

\end{document}